\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage{qgc}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\usepackage{qgc-notation}
\newcommand{\kB}{k_{\mathrm{B}}}
\newcommand{\Msun}{M_{\odot}}
\newcommand{\EG}{E_{\mathrm{G}}}
\newcommand{\order}[1]{\mathcal{O}(#1)}
\hypersetup{
  pdftitle={Double-Pulsar Drag Bounds Dissipative Sources of Diosi-Penrose Decoherence},
  pdfsubject={A ground-state bound, a drag theorem for Diosi-Penrose baths, the double-pulsar bound, and the noise that survives},
  pdfkeywords={gravitational decoherence, Diosi-Penrose, spectrum condition, fluctuation-dissipation, double pulsar, collapse models}
}
\newcommand{\Teff}{T_{\mathrm{eff}}}
\newcommand{\kstar}{k_{*}}
\newcommand{\RNS}{R_{\mathrm{NS}}}
\title{Double-Pulsar Drag Bounds Dissipative Sources\\of Di\'{o}si--Penrose Decoherence}
\author{\qgcauthor}
\date{November 12, 2026}

\begin{document}
\maketitle
\begin{abstract}
In the proposal of Di\'{o}si and Penrose a mass in a superposition of two positions
loses coherence at the rate $\Gamma=C\EG/\hbar$, first order in Newton's constant. We
ask what could produce this rate for a static superposition of equal masses. A bath in
its ground state cannot: its noise equals its absorption, which vanishes at zero
frequency when the response is continuous there. For the free linearized
gravitational field and a $1~\mu$g body the loss of coherence stays below $10^{-2}$ at all times, for separations up to a millimetre, in a scalar proxy normalized to $\EG$ (it tends to a few times
$10^{-3}$), and it is reversible. These results are standard, at second
cumulant. A bath that is not in a ground state can supply the rate, but if it
couples to the mass density through a Hamiltonian, the noise that decoheres a body
also takes momentum from it. We show that stationary, white, passive noise of
Di\'{o}si--Penrose form drags a moving body at a rate of at least
$(2\pi/3)(C\hbar G/\kB\Teff)$ times its density, with $\Teff$ the
fluctuation--dissipation temperature. If the noise keeps this form and one
temperature out to the kilometre wavelengths that a neutron star resolves, as it does
by construction in the linear-friction dissipative Di\'{o}si--Penrose model, the
orbital decay of the double pulsar PSR J0737$-$3039A/B requires
$\Teff/C>3.3\times10^{16}$~K, up to strong-field corrections of order one. This is
more than $5\times10^{27}$ above the laboratory bound on that model and excludes the
proposed $T_\beta\approx3$~K by $10^{16}$. Baths that differ between kilometre and
laboratory scales escape. Otherwise what survives is noise without
back-action: Di\'{o}si's original model with Gaussian mass-density smearing $R_0$.
Published data allow $R_0>4.5$~\AA$\;C^{1/3}$ with no upper bound and do not fix $C$.
For a uniform sphere of radius $a\gg R_0$ the rate is independent of $R_0$ to
$1.7\,R_0/a$ at every separation $d$, so one visibility measurement, with other
decoherence channels subtracted, determines $C$; for $1~\mu$g of silica
$\tau=65$~ps$/C$ at $d=1$~mm and $0.35~\mu$s$/C$ at $d=1~\mu$m.
\end{abstract}
\section{Introduction}
\label{sec:intro}

Di\'{o}si~\cite{Diosi1987,Diosi1989} and Penrose~\cite{Penrose1996} proposed that a
mass in a superposition of two locations loses coherence at the rate
\begin{equation}
  \Gamma=\frac{C\,\EG}{\hbar},\qquad
  \EG=\frac{G}{2}\iint\frac{\Delta\rho(\mathbf{x})\,\Delta\rho(\mathbf{y})}{|\mathbf{x}-\mathbf{y}|}\,d^3x\,d^3y,
  \qquad \Delta\rho=\rho_L-\rho_R ,
  \label{eq:dp-rate}
\end{equation}
where $\rho_L$ and $\rho_R$ are the mass densities of the two branches and $C$ is a
dimensionless coefficient ($C=1$ in Di\'{o}si's normalization). The rate is first
order in $G$ and refers to no environment. Reviews of gravitational
decoherence~\cite{BassiGrossardtUlbricht2017,AnastopoulosHu2022} survey the models
that contain it and the experiments that test it.

\paragraph{The question.}
The models that contain the rate~\eqref{eq:dp-rate} postulate it. We ask what kind of
physical system could produce it, in the simplest case: one body held at rest in a
superposition of two positions, so that both branches carry the same mass.

\paragraph{Why it is open.}
Two candidates present themselves. The first is the quantized gravitational field.
Master equations that treat gravitons as an environment have rates of first order in
$G$, but they decohere superpositions of different
\emph{energies}~\cite{Anastopoulos2013,Blencowe2013,OnigaWang2016}. For a spatial
superposition of one body the field gives a bounded, reversible loss of coherence
and no rate. The same holds for any bath in a ground state whose response is
continuous at zero frequency (Section~\ref{sec:known}; these results are
standard~\cite{CallenWelton1951,Kubo1966,Wightman1956,Unruh1995}). The second
candidate is a bath that is not in a ground state, for instance one at finite
temperature. Dissipative Di\'{o}si--Penrose
models~\cite{Bahrami2014,DiBartolomeo2023} postulate such a bath, with a temperature
$T_\beta$ as a new parameter, and laboratory data require only $T_\beta>10^{-13}$~K,
or $6\times10^{-12}$~K for small smearing
lengths~\cite{DiBartolomeoCarlesso2024}. Black-hole horizons are a different case:
they decohere superpositions through free, on-shell
quanta~\cite{DSW2023,DSW2024local,BiggsMaldacena2024}, which lack noise of
Di\'{o}si--Penrose form.

\paragraph{The answer.}
A bath of the second kind is bounded by celestial mechanics. If it couples to the
mass density through a Hamiltonian, the noise that decoheres a body also slows the
body when it moves, at a rate fixed by the noise strength $C$, the
fluctuation--dissipation temperature $\Teff$ of the bath and the density of the body
(Section~\ref{sec:idea}, Theorem~\ref{thm:drag}). The orbital decay of the double
pulsar PSR J0737$-$3039A/B then requires
\begin{equation}
  \Teff/C>3.3\times10^{16}~\mathrm{K}
  \label{eq:headline}
\end{equation}
(Corollary~\ref{cor:pulsar}), more than $5\times10^{27}$ above the laboratory bound
on the linear-friction dissipative Di\'{o}si--Penrose model. The bound leaves the
limit $\Teff\to\infty$, noise without
back-action~\cite{Diosi1989,TilloyDiosi2016,TilloyDiosi2017}: Di\'{o}si's original
model with a smearing length $R_0$. Its rate for a uniform sphere does not depend on
$R_0$ at any separation, so a visibility measurement determines $C$
(Sections~\ref{sec:survivor} and~\ref{sec:prediction}).

The mechanism, fluctuation--dissipation, is textbook. What is new here is the bound:
Theorem~\ref{thm:drag} applied to binary pulsars, and Corollary~\ref{cor:pulsar}.
Oppenheim \emph{et al.}\ remark that a friction term in classical--quantum gravity
could conflict with the orbital decay of binary pulsars~\cite{Oppenheim2023}; we know
of no earlier quantitative bound from orbital decay on a collapse bath. Neutron-star
\emph{heating} bounds exist on collapse models~\cite{TilloyStace2019} and on a hybrid
classical--quantum model of Newtonian gravity~\cite{Piccione2026}, and binary-pulsar
orbital decay has been used to bound the non-conservation of energy--momentum in
unimodular gravity~\cite{ChakrabortyJanaMohanty2024}.

\paragraph{What is not shown.}
The bound is conditional. First, a laboratory rate tests the noise only at
wavelengths up to the size of the body. That the noise keeps the Di\'{o}si--Penrose
form, stays white and passive, and has one temperature at the kilometre wavelengths
a neutron star resolves is an assumption. It holds by construction in a model that
postulates its kernel at every scale and damps momentum linearly, as that of
Ref.~\cite{DiBartolomeo2023} does. It does not hold for every reciprocal medium:
baths that differ between the two scales escape (Section~\ref{sec:gap}). Second, the published dissipative classical-channel
models~\cite{DiBartolomeo2021} are not bounded, because their friction does not act
on the mean orbit (Section~\ref{sec:models}). Third, Eq.~\eqref{eq:headline} is an
order-of-magnitude statement: the stars are modelled as Newtonian uniform spheres,
and strong-field corrections of order one are not computed. Fourth, the ground-state
results hold at second cumulant, for an external classical source, and for gravity
only for the free linearized field; they are not a theorem about full quantum
gravity. Finally, nothing here fixes $C$ or $R_0$, or shows that the rate exists.

\section{The idea: noise that decoheres a body also drags it}
\label{sec:idea}

\paragraph{A rate needs noise at zero frequency.}
A body in a superposition of two positions loses coherence when something acts
differently on the two positions and fluctuates. Let that something be a field
$\Phi$ that enters the Hamiltonian of the body through $\int\rho\,\Phi\,d^3x$, as a
Newtonian potential does. A fluctuation of $\Phi$ turns the relative phase of the
two branches. Fast fluctuations average out. The phase wanders steadily, and the
interference fringes fade at a constant rate, only if the fluctuations have power at
zero frequency. The Di\'{o}si--Penrose rate corresponds to one such noise: white in
time, with the spatial correlation $C\hbar G/|\mathbf{x}-\mathbf{y}|$.

\paragraph{A bath in its ground state has none.}
A bath in its ground state can take energy from a probe but cannot give any. Its
fluctuations at a frequency $\omega$ are then exactly as strong as its ability to
absorb at $\omega$. Absorption is odd in $\omega$, so if it is continuous it
vanishes at $\omega=0$. Such a bath dresses the two branches differently, which
costs a fixed, small amount of coherence, and it produces no rate. The quantized
gravitational field in its vacuum is of this kind (Section~\ref{sec:known}).

\paragraph{A bath that is not in its ground state can have the noise, and then it drags.}
A Hamiltonian coupling acts in both directions: if the field pushes on the mass, the
mass pushes on the field. A body that moves through the bath stirs it, the stirred
bath pulls back, and the body slows. Einstein's relation for a grain suspended in
water expresses this~\cite{Kubo1966}. The molecular impacts that make the grain
jitter are the same impacts that resist its motion, and the ratio of the two effects
is the temperature: $D_p=M\gamma\,\kB T$, where $D_p$ is the momentum diffusion
constant of the grain, $M$ its mass, $\gamma$ its friction rate and $\kB$
Boltzmann's constant. A hot bath jitters much for the friction it exerts, and a cold
bath drags much for its jitter. In our problem the jitter is given: it is the
Di\'{o}si--Penrose noise, of strength $C$. The friction then follows up to one
number, the temperature $\Teff$ at which the fluctuations and the dissipation of the
bath balance, and it grows as the bath gets colder. Moreover the kicks are gradients
of $\Phi$, so the factor $k^2$ of the gradients cancels the $1/k^2$ of the noise
spectrum and $D_p$ is proportional to $\int\rho^2d^3x$. The friction rate of a body
therefore depends on the body only through its density,
\begin{equation}
  \gamma=\frac{2\pi}{3}\,\frac{C\hbar G}{\kB\Teff}\,\langle\rho\rangle ,\qquad
  \langle\rho\rangle=\frac{\int\rho^2\,d^3x}{\int\rho\,d^3x},
  \label{eq:idea-drag}
\end{equation}
when the noise has this form at every wavelength the body resolves;
Theorem~\ref{thm:drag} gives the lower bound that holds when only the long
wavelengths are known.

\paragraph{Neutron stars in a binary are the test.}
The densest bodies whose motion can be timed are neutron stars, and the best timed
are the two stars of the double pulsar. Friction shrinks an orbit and shortens its
period. The measured shortening agrees with the emission of gravitational waves to
$1.3\times10^{-4}$, which leaves room for a friction rate below
$6.1\times10^{-21}~\mathrm{s}^{-1}$. At the density of a neutron star this requires
$\Teff/C>3.3\times10^{16}$~K (Corollary~\ref{cor:pulsar}). A bath at $3$~K with
Di\'{o}si--Penrose noise would drain the orbit $10^{16}$ times faster than the timing
allows.

\paragraph{What is left, and where the argument can fail.}
As $\Teff\to\infty$ at fixed noise the friction vanishes. The limit is noise without
back-action: a classical random field that kicks matter and is not kicked in return.
This is how Di\'{o}si wrote his model. There are then three cases. In a ground state
there is no rate. At finite temperature there is a rate and a drag, and the pulsars
bound it. At infinite temperature there is a rate without drag, and an
interferometer must decide (Section~\ref{sec:prediction}). The weak point is the
step from the laboratory to the star: an interferometer probes the noise at
wavelengths of micrometres, a neutron star at kilometres. A bath whose noise is cut
off, slow, or hotter at long wavelengths passes the pulsar test
(Section~\ref{sec:gap}).

\section{Conventions: visibility, noise and the energy \texorpdfstring{$\EG$}{E\_G}}
\label{sec:setting}

\paragraph{The measured quantity.}
A rigid body of mass $M$ is prepared in a superposition of two static positions a
distance $d$ apart. Both branches carry the same mass. The source is inertial and
enters as an external c-number density. The two paths are recombined and the fringe
visibility $|z(t)|$ is recorded as a function of the time $t$ spent apart, where $z$
is twice the off-diagonal element of the body's density matrix between the two
branches. A rate is a constant $\Gamma$ with $|z(t)|\propto e^{-\Gamma t}$ at late
times.

\paragraph{The rate from noise.}
Let the mass density couple to a potential operator, $H_{\rm int}=\int\rho\,\Phi\,d^3x$.
The branches differ through the which-path variable
$B(t)=\int\Delta\rho(\mathbf{x})\,\Phi(\mathbf{x},t)\,d^3x$. With
$\delta B=B-\langle B\rangle$, define its symmetrized noise and its dissipative
(absorptive) response,
\begin{equation}
  S_B(\omega)=\frac12\int\!d\tau\,e^{i\omega\tau}\bigl\langle\{\delta B(\tau),\delta B(0)\}\bigr\rangle,\qquad
  \chi''_B(\omega)=\frac{1}{2\hbar}\int\!d\tau\,e^{i\omega\tau}\bigl\langle[B(\tau),B(0)]\bigr\rangle .
  \label{eq:SB-chiB}
\end{equation}
For Gaussian fluctuations and pure dephasing,
\begin{equation}
  -\ln|z(t)|=\frac{1}{2\pi\hbar^2}\int_{-\infty}^{\infty}\!d\omega\;S_B(\omega)\,
  \frac{1-\cos\omega t}{\omega^2}.
  \label{eq:dephasing}
\end{equation}
Since $\int(1-\cos\omega t)\,\omega^{-2}d\omega=\pi t$, the late-time slope is
\begin{equation}
  \Gamma=\lim_{t\to\infty}\frac{-\ln|z(t)|}{t}=\frac{S_B(0)}{2\hbar^2}.
  \label{eq:rate-floor}
\end{equation}
A rate requires a zero-frequency floor. If $S_B(\omega)=\order{\omega^2}$ as
$\omega\to0$, the integrand of Eq.~\eqref{eq:dephasing} is bounded at small
$\omega$ and the dephasing exponent $-\ln|z|$ saturates.

\paragraph{Di\'{o}si--Penrose noise.}
Classical white potential noise with
\begin{equation}
  \langle\delta\Phi(\mathbf{x},t)\,\delta\Phi(\mathbf{y},s)\rangle=
  \frac{C\hbar G}{|\mathbf{x}-\mathbf{y}|}\,\delta(t-s),\qquad
  S_\Phi(\mathbf{k},\omega)=\frac{4\pi C\hbar G}{k^2}\ \ \text{for all }\omega,
  \label{eq:dp-noise}
\end{equation}
gives $S_B(0)=C\hbar G\iint\Delta\rho\,\Delta\rho\,|\mathbf{x}-\mathbf{y}|^{-1}=2C\hbar\EG$,
so Eq.~\eqref{eq:rate-floor} reproduces Eq.~\eqref{eq:dp-rate}. At $C=1$ this is
the noise behind Di\'{o}si's master equation
$\dot{\hat\rho}=-(G/2\hbar)\iint[\hat M(\mathbf{x}),[\hat M(\mathbf{y}),\hat\rho]]\,
|\mathbf{x}-\mathbf{y}|^{-1}$~\cite{Diosi1987,Diosi1989}, with $\hat\rho$ the density
matrix and $\hat M(\mathbf{x})$ the mass-density operator. We measure $C$ in these
Di\'{o}si units throughout. The normalization used with Penrose's prescription in
Refs.~\cite{Donadi2021,Arnquist2022} is larger by $8\pi$, so it corresponds to
$C=8\pi$; Appendix~\ref{app:norm} gives the master equation of each cited bound and
derives the factor.

\paragraph{The energy.}
$\EG$ in Eq.~\eqref{eq:dp-rate} contains the same-branch terms; they make $\EG\geq0$.
For uniform spheres of radius $a$ at centre separation $d$, with $s=d/a$,
\begin{equation}
  \EG=\frac{GM^2}{a}\,f(s),\qquad
  f(s)=\begin{cases}\dfrac{s^2}{2}-\dfrac{3s^3}{16}+\dfrac{s^5}{160}, & s<2,\\[2mm]
  \dfrac65-\dfrac1s, & s\geq2,\end{cases}
  \label{eq:EG-sphere}
\end{equation}
(Appendix~\ref{app:energy}); the two branches agree with their first three
derivatives at contact, $s=2$. The energy is tidal,
$\EG\simeq GM^2d^2/(2a^3)$, for $d\ll a$ and saturates at $(6/5)GM^2/a$ for $d\gg a$.
The point-mass expression $GM^2/d$ is the magnitude of the cross term alone; it is not
a limit of Eq.~\eqref{eq:dp-rate} for any mass distribution.

\section{Known results: a bath in its ground state gives no rate}
\label{sec:known}

The statements in this section are standard results or direct consequences of them;
the mathematics is the zero-temperature fluctuation--dissipation theorem and the
spectral support of Wightman functions. We state them with their hypotheses because
the drag theorem of Section~\ref{sec:drag} addresses what they leave open.
Throughout, the bath is kept to second cumulant and the static source enters as an
external c-number density.

\subsection{Any ground state: the noise is the absorption}

Let $H\geq0$ generate a time translation of the laboratory under which the bath state
and both branch configurations are stationary, and let $\Omega$ be a ground state,
$H\Omega=0$. No spatial symmetry is assumed: the Earth, the apparatus and the source
may break every spatial translation. The proposition says that the noise then
equals the absorption at each frequency, and that a soft enough absorption bounds
the loss of coherence for all time.

\begin{proposition}[Ground state; standard]
\label{prop:ground}
(i) $S_B(\omega)=\hbar|\chi''_B(\omega)|$ for $\omega\neq0$, and $S_B(0)=\hbar\chi''_B(0^+)$
when the limit exists. (ii) The rate vanishes if and only if the Fej\'{e}r mean of
$\chi''_B$ at $\omega=0$ vanishes and the spectral measure of $\delta B\,\Omega$ has no
atom at $\omega=0$. (iii) If
$\Lambda_2\equiv\pi^{-1}\int_0^\infty\chi''_B(\omega)\,\omega^{-2}d\omega$ is finite, then
\begin{equation}
  -\ln|z(t)|\leq\frac{2\Lambda_2}{\hbar}\quad\text{for all }t,\qquad
  -\ln|z(t)|\xrightarrow{\;t\to\infty\;}\frac{\Lambda_2}{\hbar}.
  \label{eq:all-times}
\end{equation}
\end{proposition}

\begin{proof}
With $H\Omega=0$ and $H\geq0$, the spectral measure of $\delta B\,\Omega$ lives on
$E\geq0$, so $\langle\delta B(t)\delta B\rangle$ has its Fourier support at
$\omega\geq0$ and $\langle\delta B\,\delta B(t)\rangle$ at $\omega\leq0$; (i) is the
zero-temperature fluctuation--dissipation theorem~\cite{CallenWelton1951,Kubo1966}.
Then Eq.~\eqref{eq:dephasing} reads
$-\ln|z(t)|=(\pi\hbar)^{-1}\int_0^\infty\chi''_B(\omega)(1-\cos\omega t)\,\omega^{-2}d\omega$.
Substituting $x=\omega t$ in $-\ln|z|/t$ gives (ii); an atom at $\omega=0$ would add a
term growing as $t^2$. Bounding $1-\cos\omega t\leq2$ and applying the
Riemann--Lebesgue lemma gives (iii).
\end{proof}

\noindent In (ii), the Fej\'{e}r mean of $\chi''_B$ at $\omega=0$ is
$\lim_{t\to\infty}\int_0^\infty\chi''_B(\omega)\,2(1-\cos\omega t)/(\pi t\,\omega^2)\,d\omega$;
it equals $\chi''_B(0^+)$ when that limit exists. The proposition means that a
ground-state bath produces a rate only if its absorption stays finite down to zero
frequency. Since $\chi''_B$ is odd in $\omega$, that requires a response that is
discontinuous at $\omega=0$: a Di\'{o}si--Penrose rate would need
$\chi''_B(0^+)=2C\EG$, that is, a response tail $\chi_B(t)\simeq4C\EG/(\pi t)$ of the
bath to the which-path variable. This is the loophole that the proposition leaves.
For $\chi''_B\propto\omega^s$ at small $\omega$, a rate needs $s\leq0$; Ohmic baths,
$s=1$, give $-\ln|z|\propto\ln t$, and only $s>1$ gives a bounded
exponent~\cite{Unruh1995,Leggett1987,PalmaSuominenEkert1996}.

A finite reorganization energy $\pi^{-1}\int_0^\infty\chi''_B\,\omega^{-1}d\omega$
suffices for (ii), but it does not bound decoherence on laboratory times: a $\chi''_B$
that is flat over a band $[\omega_{\rm IR},\omega_{\rm UV}]$ and normalized to
reorganization energy $\EG$ mimics Eq.~\eqref{eq:dp-rate} with
$C_{\rm eff}=\pi/[2\ln(\omega_{\rm UV}/\omega_{\rm IR})]$ for
$1/\omega_{\rm UV}\ll t\ll1/\omega_{\rm IR}$, which is $0.07$ between $0.1$~ps and
$1$~ms. The all-times bound~\eqref{eq:all-times} is the statement that excludes this.

\subsection{The free linearized gravitational field}

In a thermal equilibrium (Kubo--Martin--Schwinger, KMS) state at inverse
temperature $\beta$, the fluctuation--dissipation
theorem gives $S_B(\omega)=\hbar\chi''_B(\omega)\coth(\beta\hbar\omega/2)$, so
\begin{equation}
  S_B(0)=\frac{2}{\beta}\lim_{\omega\to0}\frac{\chi''_B(\omega)}{\omega}:
  \label{eq:fdt-floor}
\end{equation}
a floor at finite temperature needs an Ohmic response. The vacuum restricted to a
Rindler wedge~\cite{BisognanoWichmann1975}, or for a conformal field to a causal
diamond~\cite{CasiniHuertaMyers2011}, is KMS for its modular flow; describing the
vacuum in modular time adds no excitations. A free massless field obeys
$\Box\hat\phi=0$, so its commutator, and hence $\chi''_B$, is a c-number supported on
$\omega=\pm c|\mathbf{k}|$, the same in every state. Inhomogeneity of the laboratory
changes the propagator only at order $GM_\oplus/(R_\oplus c^2)=7\times10^{-10}$.
Weight at $\omega\to0$ comes only from $k\to0$. For two equal spheres with form factor
$\tilde\rho(k)$,
\begin{equation}
  \bigl\langle|\Delta\tilde\rho_{\mathbf{k}}|^2\bigr\rangle
  =2\,\tilde\rho(k)^2\Bigl(1-\frac{\sin kd}{kd}\Bigr)
  \;\xrightarrow{\;kd\to0\;}\;\tfrac13 M^2k^2d^2 .
  \label{eq:drho}
\end{equation}
Take as a scalar proxy a propagating field normalized so that its reorganization
energy, $\pi^{-1}\int_0^\infty\chi''_B\,\omega^{-1}d\omega$, equals $\EG$
(Appendix~\ref{app:energy}). Then
\begin{equation}
  \chi''_B(\omega)=\frac{G\omega}{c}\bigl\langle|\Delta\tilde\rho_{\omega/c}|^2\bigr\rangle
  \;\simeq\;\frac{GM^2d^2}{3c^3}\,\omega^3\qquad(\omega d/c\ll1),
  \label{eq:J}
\end{equation}
which is super-Ohmic. Only a difference of branch \emph{energies} makes it Ohmic.
That is the channel of the graviton master
equations~\cite{Anastopoulos2013,Blencowe2013,OnigaWang2016}, whose rates are first
order in $G$ for superpositions of different energies and vanish for the equal-mass
spatial superposition considered here. Linearized general relativity has less
infrared response than the proxy. Its Newtonian potential is fixed by the constraint,
an instantaneous real kernel with $\chi''=0$ that fluctuates only through the matter
that sources it, at order $G^2$. Its radiative tensor modes couple through the
trace-free quadrupole difference of the branches,
$\chi''_{\rm TT}=(G/5c^5)\,|\Delta Q^{\rm TF}|^2\,\omega^5$, which for
$|\Delta Q^{\rm TF}|^2=\frac23M^2d^4$ (quadrupoles about one branch, the origin of
the proper-detector frame; about an origin at distance $D$ the difference grows by
terms of order $M^2D^2d^2$, still $\propto\omega^5$) is $\frac25(\omega d/c)^2$ times
Eq.~\eqref{eq:J}, less than the proxy for $\omega d/c\ll1$. The response of the field is therefore too soft at low frequency
for a floor, in the vacuum and at any temperature:

\begin{proposition}[Field channel]
\label{prop:field}
For a static inertial source with equal branch masses, $S_B(0)=0$ and the dephasing
exponent saturates in the vacuum and in every thermal state of the free linearized
field, including states that are KMS for modular flow. In a stationary Gaussian state
with mode occupation $n(\omega)$, $S_B(0)=0$ if and only if
$\lim_{\omega\to0^+}n(\omega)\,\chi''_B(\omega)=0$, and the exponent saturates if and
only if $\int_0n(\omega)\,\chi''_B(\omega)\,\omega^{-2}d\omega<\infty$, for example if
$n\chi''_B=\order{\omega^{1+\delta}}$ with $\delta>0$.
\end{proposition}

\begin{proof}
For a free field $S_B=\hbar\chi''_B\,[1+2n(\omega)]$ with $\chi''_B$ state-independent
and $\propto\omega^3$ or softer at small $\omega$. The vacuum, $n=0$, is
Proposition~\ref{prop:ground}. A thermal state has $2n\simeq2/(\beta\hbar\omega)$, so
$S_B=\order{\omega^2}$. For the vacuum and thermal states
$S_B(\omega)/\omega^2$ is therefore integrable at $\omega=0$ and
Eq.~\eqref{eq:dephasing} converges as $t\to\infty$; in general $S_B(0)=0$ is the
stated limit and integrability is the stated condition.
\end{proof}

\noindent The free field gives a static equal-mass superposition no rate, whatever
its temperature. The occupation condition is not automatic. A statistically homogeneous
stochastic gravitational-wave background with strain spectrum $S_h\propto\omega^{-4}$
violates it and gives a white floor at first order in $G$, but $\propto M^2d^4$, not
of Di\'{o}si--Penrose form. In the tensor channel such a background has an
infrared-divergent energy density, so it can only be band-limited. At closure density
at $1$~Hz its rate is $3\times10^{-8}$ of Eq.~\eqref{eq:dp-rate} for the benchmark of
Section~\ref{sec:prediction} at $d=1$~mm.

For the vacuum, Proposition~\ref{prop:ground}(iii) makes the statement quantitative.
For $1~\mu$g of silica the proxy~\eqref{eq:J} gives $\Lambda_2/\hbar=1.1\times10^{-3}$
at $d=2a$ and $4.2\times10^{-3}$ at $d=1$~mm, of order $GM^2/(\hbar c)=2.1\times10^{-3}$;
for $\omega d/c\ll1$ the tensor channel gives less. By Eq.~\eqref{eq:all-times} the
coherence loss $-\ln|z(t)|$ stays below $2\Lambda_2/\hbar$, which is
$2.2\times10^{-3}$ at $d=2a$ and $8.3\times10^{-3}$ at $d=1$~mm, at all times; it tends
to $\Lambda_2/\hbar$ and is reversible: it is the overlap of the field states dressing the two branches, not a
rate. Direct calculations agree. In the graviton vacuum, the decoherence functional of
a spatial superposition that is opened and closed again approaches a constant at late
times rather than growing linearly~\cite{KannoSodaTokuda2021}. The which-path
information radiated by a superposition is set by the time taken to recombine it,
not by the time it is held apart~\cite{DSW2022newton}, and in the inertial Minkowski
vacuum it does not grow with the holding time~\cite{DSW2023}.

\subsection{The covariant case, and what these results leave open}

If the state is invariant under spacetime translations and the energy--momentum
spectrum lies in the forward cone, the zero follows without computing any response:

\begin{proposition}[Spectrum condition; standard]
\label{prop:spectrum}
Let $\Omega$ be invariant under spacetime translations $U(a)=e^{iP\cdot a}$, let the
joint spectrum of $P^\mu$ lie in the closed forward cone $\bar V_+$, let
$\Phi(x)=U(x)\Phi(0)U(x)^\dagger$ (local or gravitationally dressed) have a locally
finite connected two-point spectral measure $\mu$, and let the source be rigid. Then
$S_B(0)=0$.
\end{proposition}

\begin{proof}
In this proof $\hbar=1$: $p=(p^0,\mathbf{p})$ is a wave four-vector and
$\mathbf{p}$ is the wavevector called $\mathbf{k}$ elsewhere. With $P|\Omega\rangle=0$,
$\langle\Omega|\Phi(x)\Phi(0)|\Omega\rangle_c=\int e^{-ip\cdot x}\,d\mu(p)$ with
$\mathrm{supp}\,\mu\subset\bar V_+$. The zero-frequency noise of $B$ is the density at
$p^0=0$ of $|\Delta\tilde\rho(\mathbf{p})|^2d\mu(p)$ and its mirror image,
$S_B(0)=c_0\lim_{\varepsilon\to0}\varepsilon^{-1}\int_{0\leq p^0\leq\varepsilon}
|\Delta\tilde\rho|^2\,d\mu$, with $c_0$ a convention-dependent constant. On the support
$|\mathbf{p}|\leq\varepsilon/c$, and a rigid body has
$|\Delta\tilde\rho|^2=4|\tilde\rho|^2\sin^2(\mathbf{p}\cdot\mathbf{d}/2)\leq M^2|\mathbf{p}|^2d^2$, so
\begin{equation}
  S_B(0)\leq c_0\lim_{\varepsilon\to0}\frac{M^2d^2}{c^2}\,\varepsilon\,
  \mu\bigl(\{p^0\leq\varepsilon\}\bigr)=0
  \label{eq:nogo2-bound}
\end{equation}
by local finiteness.
\end{proof}

\noindent Since the cone implies $P^0\geq0$, Proposition~\ref{prop:spectrum} is the
special case of Proposition~\ref{prop:ground} in which the cone and the dipole
suppression of an equal-mass source supply $\chi''_B(0^+)=0$. An atom of $\mu$ at
$p=0$ is weighted by $|\Delta\tilde\rho(0)|^2=0$, so it needs no separate assumption.
This is a standard consequence of the spectral support of Wightman
functions~\cite{Wightman1956,Haag1996} combined with the dipole suppression of an
equal-mass source. The Lorentz-cone support forces, for any covariant field coupled
to a source with vanishing monopole difference, the conclusion that the theory of
dephasing reaches for Ohmic and super-Ohmic
baths~\cite{Unruh1995,Leggett1987,PalmaSuominenEkert1996}. In asymptotically flat
gravity the cone would follow from positivity of the total energy, which we do not
derive.

The propositions leave open whatever breaks one of their hypotheses.
\begin{itemize}
\item \emph{The state is not a ground state.} In a thermal, stationary
non-equilibrium or infinite-temperature state the generator of time translations
that leaves the state invariant is not bounded below; for a thermal state of an
infinite system its spectrum is all of $\mathbb{R}$. This is the class of
Section~\ref{sec:drag}. Relativistic collapse
models escape the same way: a mediating field at each spacetime
point~\cite{Bedingham2011}, a scalar field whose energy spectrum takes all real
values~\cite{Pearle2015}, a clock field that fixes the foliation~\cite{VaidhyanathanMilburn2025},
or classical noise with a Lorentz-invariant correlation, which as a classical field
need not have a positive generator. Why such noise is hard to reconcile with a stable
vacuum is the subject of a long
literature~\cite{Pearle1999,Pearle2005,Tumulka2006,Myrvold2017,JonesGasbarriBassi2021,Diosi2022GKLS,Diosi2024hybrid}.
Gundhi, Di\'{o}si and Carlesso obtain a finite energy rate for Lorentz-invariant,
non-Markovian noise~\cite{GundhiDiosiCarlesso2026}; their dynamics still excites the
vacuum, as they note, and the finite rate comes from a normal-ordering prescription
applied to the evolved observables, which is not a positive map on states. The model
therefore supplies no stationary positive-energy bath with a floor, and its kernel is
not of Di\'{o}si--Penrose form.
\item \emph{Killing horizons} replace the positive generator of laboratory time by a
boost generator with spectrum $\mathbb{R}$. They decohere at rates set by horizon
data that vanish for an inertial laboratory without a
horizon~\cite{DSW2023,DSW2024local,DSW2022,WilsonGerow2024}.
\item \emph{Non-inertial laboratories.} The generator of the co-rotating frame is not
bounded below. A source fixed on the rotating Earth radiates branch-dependently at a
rate of order $10^{-49}$ of Eq.~\eqref{eq:dp-rate} in the scalar proxy, and less in
general relativity, where the dipole does not radiate.
\item \emph{A quantized source.} Internal dynamics that diffuse the source's trajectory
lie outside the c-number treatment~\cite{MoreiraCeleri2026}. So does the source's own
Gauss-law sector, where boosts are spontaneously broken; we conjecture that its
corrections are of higher order in $GM$ than the leading term, but have not shown it.
\item \emph{Beyond second cumulant}: higher cumulants of the bath are not controlled
by these propositions.
\item \emph{Non-unitary dynamics}: Penrose-type objective reduction~\cite{Penrose1996}
and collapse models whose record is a sequence of jumps with a stable
vacuum~\cite{Tilloy2018,PiccioneBassi2025} lie outside the bath framework.
\end{itemize}

\section{The drag theorem and the double-pulsar bound}
\label{sec:drag}

This section makes the argument of Section~\ref{sec:idea} precise for a bath with a
zero-frequency floor. Theorem~\ref{thm:drag} is the Einstein relation, the classical
content of the fluctuation--dissipation theorem~\cite{CallenWelton1951,Kubo1966} and
of the link between decoherence and friction in quantum Brownian
motion~\cite{Caldeira1983}, applied to Di\'{o}si--Penrose noise. What is new is the
bound from binary neutron stars and the identification of $\Teff/C$ as the parameter
that the orbital decay bounds.

\subsection{The drag theorem: friction from the noise and one temperature}

Let $H_{\rm int}=\int\rho\,\Phi\,d^3x$ with $\Phi$ a bath operator, and let
$\Phi_{\mathbf{k}}$ be its spatial Fourier transform. Per unit volume
define the symmetrized noise and the dissipative response
\begin{equation}
  S(\mathbf{k},\omega)=\frac12\int\!dt\,e^{i\omega t}\bigl\langle\{\Phi_{\mathbf{k}}(t),\Phi_{-\mathbf{k}}\}\bigr\rangle,\qquad
  \chi''(\mathbf{k},\omega)=\frac{1}{2\hbar}\int\!dt\,e^{i\omega t}\bigl\langle[\Phi_{\mathbf{k}}(t),\Phi_{-\mathbf{k}}]\bigr\rangle .
  \label{eq:S-chi}
\end{equation}
Fix a wavenumber $\kstar$ and a speed $v_{\max}$, and assume:
\begin{list}{}{\setlength{\labelwidth}{2.6em}\setlength{\labelsep}{0.5em}%
\setlength{\leftmargin}{3.1em}}
\item[(H)] \emph{Reciprocity:} the operator $\rho$ couples to is the one that
carries the noise, through a Hamiltonian (or Schwinger--Keldysh) coupling, so $S$ and
$\chi''$ come from the same correlator.
\item[(S)] \emph{Stationarity:} the bath state is stationary, homogeneous and
isotropic in a rest frame, at scales $\geq1/\kstar$.
\item[(DP)] \emph{Di\'{o}si--Penrose noise:} $S(k,0)=4\pi C\hbar G/k^2$ for $k\leq\kstar$.
\item[(W)] \emph{Whiteness over the drift band:} $\chi''(k,\omega)/\omega$ equals its
$\omega\to0$ value for $|\omega|\leq\kstar v_{\max}$, $k\leq\kstar$.
\item[(F)] \emph{Finite positive temperature:}
$\Teff(k)\equiv S(k,0)/\bigl(2\kB\,\partial_\omega\chi''(k,0)\bigr)\in(0,\infty)$ for
$k\leq\kstar$, with $\Teff\equiv\sup_{k<\kstar}\Teff(k)<\infty$; a KMS state at
temperature $T$ has $\Teff\equiv T$.
\item[(P)] \emph{Passivity:} $\omega\chi''(k,\omega)\geq0$ at every $k$ and $\omega$.
This holds in every KMS state at $T>0$; for other states it is a separate assumption.
\item[(L)] \emph{Linear response:} the bath responds linearly to the body's density,
so the friction is linear in the velocity for all $|\mathbf{v}|\leq v_{\max}$.
\end{list}
$\Teff$ is a fluctuation--dissipation parameter, not the thermodynamic temperature of
any identified degrees of freedom. The theorem bounds the friction on a moving body
from below, using only the noise at wavenumbers below $\kstar$.

\begin{theorem}[Drag]
\label{thm:drag}
Under (H), (S), (DP), (W), (F), (P) and (L), a body moving with velocity $\mathbf{v}$,
$|\mathbf{v}|\leq v_{\max}$, relative to the rest frame feels
$\mathbf{F}=-M\gamma\mathbf{v}$ with
\begin{equation}
  \gamma\;\geq\;\frac{2\pi}{3}\,\frac{C\hbar G}{\kB\Teff}\;\rho_{\kstar},\qquad
  \rho_{\kstar}\equiv\frac1M\int_{k<\kstar}\frac{d^3k}{(2\pi)^3}\,|\rho_{\mathbf{k}}|^2 .
  \label{eq:drag}
\end{equation}
\end{theorem}

\begin{proof}
Uniform motion gives $\rho_{\mathbf{k}}(t)=\rho_{\mathbf{k}}e^{-i\mathbf{k}\cdot\mathbf{v}t}$,
so the body drives mode $\mathbf{k}$ at $\omega=\mathbf{k}\cdot\mathbf{v}$. By (H),
(S) and (L), $\langle\Phi_{\mathbf{k}}\rangle=-\chi(\mathbf{k},\mathbf{k}\cdot\mathbf{v})
\rho_{\mathbf{k}}$, and the self-force is
\begin{equation}
  \mathbf{F}=-\int\rho\,\nabla\langle\Phi\rangle\,d^3x
  =-\int\frac{d^3k}{(2\pi)^3}\,\mathbf{k}\,\chi''(\mathbf{k},\mathbf{k}\cdot\mathbf{v})\,|\rho_{\mathbf{k}}|^2 ,
  \label{eq:selfforce}
\end{equation}
because $\chi'$ is even in $\omega$ and drops out against the odd factor
$\mathbf{k}$. The power dissipated in mode $\mathbf{k}$,
$(\mathbf{k}\cdot\mathbf{v})\chi''(\mathbf{k},\mathbf{k}\cdot\mathbf{v})|\rho_{\mathbf{k}}|^2$,
is non-negative by (P), so restricting the integral to $k<\kstar$ can only lower the
drag. There, (W) gives $\chi''(\mathbf{k},\mathbf{k}\cdot\mathbf{v})=(\mathbf{k}\cdot\mathbf{v})\,
\partial_\omega\chi''(k,0)$; isotropy replaces $k_ik_j$ by $\delta_{ij}k^2/3$; and (F)
with (DP) gives
\begin{equation}
  \partial_\omega\chi''(k,0)=\frac{S(k,0)}{2\kB\Teff(k)}\geq\frac{2\pi C\hbar G}{\kB\Teff\,k^2}.
  \label{eq:slope}
\end{equation}
The factor $k^2$ cancels, and Eq.~\eqref{eq:drag} follows.
\end{proof}

\noindent The theorem says that the friction rate is the noise strength divided by
the temperature, times the density of the body within the band $k<\kstar$. No other
property of the bath enters.

\begin{remark}[Reading the bound]
\label{rem:drag}
(i) In classical form $\gamma=(4\pi/3)G\rho_{\kstar}/\kappa_{\rm FDR}$ with the
fluctuation--dissipation rate
$\kappa_{\rm FDR}\equiv2\kB\Teff/(C\hbar)$, in which $\hbar$ cancels. The laboratory
rate fixes $C$; the drag bounds $\Teff/C$.
If $\Teff(k)$ is unbounded on $k<\kstar$, (F) fails and the bound degenerates; this is
escape (E4) of Section~\ref{sec:gap}.
(ii) Writing the momentum diffusion as $D_p=\frac12\int k_ik_j\,S(k,0)|\rho_{\mathbf{k}}|^2$,
Eq.~\eqref{eq:drag} is the Einstein relation $\gamma=D_p/(M\kB\Teff)$. A Markovian
model whose centre-of-mass momentum relaxes to a Maxwellian at $\Teff$ is covered,
whether or not a bath is written down, provided its friction is linear in the
velocity up to orbital speeds and its noise satisfies (DP), (W) and (P) at
$k\leq\kstar$.
(iii) At $\kstar=10/R$, $\rho_{\kstar}/\bar\rho=0.909$ for a uniform sphere of radius
$R$ and mean density $\bar\rho$, $1.42$ for $\rho\propto1-r^2$ and $1.64$ for an $n=1$
polytrope. The uniform sphere is the conservative case.
(iv) Treating a body as rigid with linear friction requires its centre-of-mass
motion not to be thermal in the bath, $Mv^2\gg\kB\Teff$, so that the fluctuating
force is negligible against the drag. Many-body versions of dissipative collapse can
differ: collective pair friction in a Fock-space formulation gives a stationary
per-particle temperature of order $2T_\beta/N$ at collapse temperature
$T_\beta$~\cite{Gomes2026}. Under the stated condition such effects only lower the
centre-of-mass temperature, and the bound tightens.
(v) By Kramers--Kronig, (P), (W) and (F) also imply a static response
$\chi'(k,0)\geq(2/\pi)\int_0^{\kstar v_{\max}}\chi''\,\omega^{-1}d\omega$, a
renormalization of Newton's constant with $\delta G/G\geq C\hbar\kstar v_{\max}/(\pi\kB\Teff)$,
which is $5\times10^{-26}$ at the bound below: the bath does not otherwise modify
Newton's law observably.
\end{remark}

The next lemma converts a friction rate into the observable of pulsar timing, the
rate of change $\dot P_b$ of the orbital period $P_b$.

\begin{lemma}[Orbital decay]
\label{lem:orbit}
Two bodies of masses $M_1,M_2$ with drags $\gamma_1,\gamma_2$ in a bound orbit feel a
drag $-\Gamma_{\rm orb}\mathbf{v}$ on their relative velocity,
$\Gamma_{\rm orb}=(\gamma_1M_2+\gamma_2M_1)/(M_1+M_2)\geq\min\gamma_i$; the orbital
binding energy grows at the relative rate $2\Gamma_{\rm orb}$, and
$\dot P_b/P_b=-3\Gamma_{\rm orb}$.
\end{lemma}

\begin{proof}
Write $M=M_1+M_2$, $\mu=M_1M_2/M$ and $\mathbf{v}$ for the relative velocity. In the
centre-of-mass frame $\mathbf{v}_1=(M_2/M)\mathbf{v}$ and
$\mathbf{v}_2=-(M_1/M)\mathbf{v}$, so the drag on the relative velocity is
$-\Gamma_{\rm orb}\mathbf{v}$. The velocity $\mathbf{w}$ of the centre of mass
relative to the rest frame enters only as the constant differential acceleration
$-(\gamma_1-\gamma_2)\mathbf{w}$, which does no secular work on the orbital energy at
linear order. With $\dot E=-\mu\Gamma_{\rm orb}v^2$ and Kepler's law,
$\dot a=-2\Gamma_{\rm orb}a$ for the semi-major axis, and $P_b\propto a^{3/2}$ gives
$\dot P_b/P_b=-3\Gamma_{\rm orb}$, independent of the eccentricity to this order.
\end{proof}

\subsection{The double-pulsar bound on \texorpdfstring{$\Teff/C$}{T\_eff/C}}

By the lemma, a limit on any unexplained shortening of the period is a limit on the
friction. PSR J0737$-$3039A/B has $P_b=0.1022515593$~d and observed
$\dot P_b=-1.247920(78)\times10^{-12}$; after subtracting the external terms its
orbital decay agrees with the quadrupole formula to $1.3\times10^{-4}$ at $95\%$
confidence~\cite{Kramer2021}.

Any additional decay therefore obeys
\begin{equation}
  \Gamma_{\rm orb}<\gamma_{\max}=\frac{1.3\times10^{-4}\,|\dot P_b|}{3P_b}=6.1\times10^{-21}~\mathrm{s}^{-1}.
  \label{eq:gammamax}
\end{equation}
Both bodies are neutron stars, of measured masses $1.338$ and
$1.249\,\Msun$~\cite{Kramer2021}. We model each as a uniform sphere of $M=1.2\,\Msun$ and
$\RNS=14$~km, lighter and larger than the real stars and therefore of lower density,
$\bar\rho=2.1\times10^{17}$~kg\,m$^{-3}$. Each star moves about the centre of mass at
$300$--$325$~km\,s$^{-1}$, so $v_{\max}=10^3$~km\,s$^{-1}$ also covers a centre-of-mass
velocity of several hundred km\,s$^{-1}$ relative to the bath. With $\kstar=10/\RNS$,
(W) and (L) are needed only up to $\kstar v_{\max}=714~\mathrm{s}^{-1}$ at kilometre
wavelengths. Along the orbit the velocity turns at
$2\pi/P_b=7.1\times10^{-4}$~s$^{-1}$, six orders below this band, so the theorem
applies instantaneously along the orbit, with corrections of relative order $10^{-6}$.

\begin{corollary}[Pulsar bound]
\label{cor:pulsar}
For the Newtonian uniform-sphere model of the two stars described above, every bath
obeying the hypotheses of Theorem~\ref{thm:drag} at $\kstar=10/\RNS$ and
$v_{\max}=10^3$~km\,s$^{-1}$ satisfies
\begin{equation}
  \frac{\Teff}{C}>\frac{2\pi\hbar G\,(0.909\,\bar\rho)}{3\kB\gamma_{\max}}
  =3.3\times10^{16}~\mathrm{K},
  \label{eq:pulsar-bound}
\end{equation}
equivalently $\kB\Teff/C>2.8$~TeV or $\kappa_{\rm FDR}>8.6\times10^{27}~\mathrm{s}^{-1}$.
\end{corollary}

\noindent Hypothesis (DP) is a statement at $k\leq10/\RNS=7\times10^{-4}$~m$^{-1}$. A
laboratory rate does not test it there: for $d\geq2a$ the small-$k$ part of $\EG$ is
suppressed by $|\Delta\tilde\rho|^2\propto k^2$, so the rate fixes the kernel only at
$k\gtrsim1/a$. The corollary therefore bounds models whose kernel and single
temperature are postulated at every $k$, such as the linear-friction dissipative
Di\'{o}si--Penrose model of Section~\ref{sec:models}, and not every reciprocal
medium; baths that differ between the two scales are the escapes of
Section~\ref{sec:gap}.

The bound is an order-of-magnitude statement. Strong-field corrections
(compactness $GM/Rc^2=0.13$ for the model star, $0.15$--$0.16$ for the measured
masses at $12$~km) are of order one; a realistic stellar profile raises
$\rho_{\kstar}$ (Remark~\ref{rem:drag}) and strengthens it. With the measured masses
and a radius of $12$~km the bound is $5.6\times10^{16}$~K. A drag only adds decay, so
a one-sided limit from the measured ratio
$\dot P_b^{\rm GW}/\dot P_{b,\rm GR}^{\rm GW}=0.999963(63)$~\cite{Kramer2021} is about
twice as strong; we quote the two-sided value. Free fields at $T>0$ are not
constrained: their spectral weight sits on $|\omega|=ck$, so $S(k,0)=0$ and they fail
(DP). Binary-pulsar timing has been used as a probe of friction from a medium for dark
matter~\cite{Pani2015}, and the finite-temperature question for gravitational
decoherence was raised for the classical-channel models~\cite{DiBartolomeo2021}.

\paragraph{The granular part.}
If the bath couples to the full density with Gaussian smearing $R_0$, the
discreteness of the matter adds to $\rho_{\kstar}$ a piece from $k\sim1/R_0$,
$m_n\bar S/(8\pi^{3/2}R_0^3)$, where $m_n$ is the nucleon mass and $\bar S$ is the
static structure factor of the stellar matter averaged with weight
$k^2e^{-k^2R_0^2}$; it requires (W) up to the frequencies of the matter's own density
fluctuations at $k\sim1/R_0$. For uncorrelated nucleons ($\bar S=1$) it would be
$0.18\,\bar\rho$ at $R_0=1$~fm, but neutron-star matter is a degenerate liquid with a
spacing of $2$~fm: at $R_0=1$~fm the free-Fermi-gas structure factor and the nucleon's
mass form factor give $\bar S\approx0.4$ and a piece of about $0.07\,\bar\rho$; at
$R_0=4.5$~\AA{} the density fluctuations are those of a nearly incompressible liquid
with sound speed $c_1$, $\bar S\approx\hbar k/(2m_nc_1)\sim10^{-6}$, and the piece is of
order $10^{-6}$~kg\,m$^{-3}$. It only strengthens the bound.

\subsection{Which published models the bound reaches}
\label{sec:models}

\paragraph{Dissipative Di\'{o}si--Penrose.}
The Di\'{o}si--Penrose model needs a short-distance cutoff to keep its energy increase
finite~\cite{GhirardiGrassiRimini1990}. Bahrami, Smirne and Bassi introduced
dissipation to tame that increase, and found that it does not reconcile the model with
data unless the cutoff is kept artificially large or the model is applied only to
massive systems~\cite{Bahrami2014}; the analogous dissipative and
coloured extensions of continuous spontaneous localization are bounded in
Refs.~\cite{SmirneBassi2015,TorosGasbarriBassi2017}. The linear-friction model of
Ref.~\cite{DiBartolomeo2023} adds friction at a collapse temperature $T_\beta$ to the
kernel $D_k=4\pi\hbar G\,e^{-R_0^2k^2}/k^2$. Its centre-of-mass damping
$\Gamma=\hbar^2\eta/(2M\kB T_\beta)$, with $\eta$ the $k^2$-weighted Di\'{o}si--Penrose
diffusion~\cite{DiBartolomeoCarlesso2024}, is Eq.~\eqref{eq:drag} at $C=1$,
$\Teff=T_\beta$. Corollary~\ref{cor:pulsar} gives $T_\beta>3.3\times10^{16}$~K for
$R_0\ll\RNS$. We have made this identification only for the linear-friction model;
another dissipative construction is bounded if it meets the conditions of
Remark~\ref{rem:drag}(ii). Levitated-mechanics data exclude $T_\beta<10^{-13}$~K for
$R_0<1~\mu$m and $T_\beta<6\times10^{-12}$~K for
$R_0<10^{-8}$~m~\cite{DiBartolomeoCarlesso2024}; the pulsar bound is stronger by
$3\times10^{29}$ and $5.5\times10^{27}$, respectively. The second range contains the
X-ray floor of Section~\ref{sec:survivor} and the point $R_0=10^{-15}$~m discussed
next, so the improvement is
more than $5\times10^{27}$. An earlier levitated-magnet test bounds the related
collisional model~\cite{Vinante2020}, not $T_\beta$ of this one. The pulsar bound
excludes the parameter point $R_0=10^{-15}$~m,
$T_\beta\approx3$~K (the temperature of the cosmic microwave background) discussed in
Ref.~\cite{DiBartolomeoCarlesso2024} by $10^{16}$. At $T_\beta>3\times10^{16}$~K the
dissipative model is plain Di\'{o}si--Penrose for every laboratory observable, so the
X-ray bounds of Section~\ref{sec:survivor} apply to it unchanged.

\paragraph{Classical-channel and classical--quantum gravity.}
The models of Kafri, Taylor and Milburn~\cite{KafriTaylorMilburn2014} and of Tilloy
and Di\'{o}si~\cite{TilloyDiosi2016} treat the Newtonian field as classical and
sourced by a measurement record; the feedback formulation of
Ref.~\cite{GaonaReyes2021} is of the same kind. Without friction the response of the
potential to the signal is instantaneous and real, $\chi''=0$, and there is no drag.
Dissipative generalizations that thermalize to a finite effective temperature
exist~\cite{DiBartolomeo2021}, but Corollary~\ref{cor:pulsar} does not bound them as
published. In the dissipative Tilloy--Di\'{o}si model the friction acts on the
deviation of each body's momentum from its classical trajectory, so the bath in
effect moves with each body and the mean orbit is not damped; this is the co-moving
escape at the end of Section~\ref{sec:gap}. The dissipative Kafri--Taylor--Milburn
model is formulated for two trapped oscillators and does not describe an orbit. A
variant whose friction acted linearly on the full momentum would have
Di\'{o}si--Penrose noise at $C=1$, would fall under Theorem~\ref{thm:drag} through
the Einstein relation, and would require $\Teff>3.3\times10^{16}$~K; we know of no
published model of this kind.
The absence of drag also holds for the Newtonian limit of classical--quantum
gravity~\cite{Oppenheim2023PRX,Layton2023}, where the potential is classical and
diffusive and friction terms are possible but not included; a friction term would
set a temperature scale and break Lorentz invariance~\cite{Oppenheim2023}. A
frictionless classical--quantum model sits at $\Teff=\infty$: the drag vanishes, and
the trade-off of that framework between decoherence and
diffusion~\cite{Oppenheim2023} bounds the diffusion of the potential, not a
temperature.

\subsection{The escapes: no back-action, or a scale-dependent bath}
\label{sec:gap}

Corollary~\ref{cor:pulsar} leaves open the limit $\Teff\to\infty$ at fixed noise. In
that limit $\chi''\to0$ while $S$ stays finite, so the drag vanishes. It is noise
without back-action: a classical potential field acting on matter, whose reduced
dynamics is the random-unitary Di\'{o}si--Penrose master equation with Hermitian
Lindblad operators~\cite{Diosi1989}; in the classical-channel construction it is the
floor set by the principle of least decoherence~\cite{TilloyDiosi2017}. For a bath with a finite-dimensional or type-I
algebra the limit is its tracial state; a quantum field algebra of type III has no
tracial state, and only the limit, or a classical noise field, realizes it. Classical
stochastic gravitational fields acting on matter belong to this
class~\cite{Asprea2021}. If $\Teff$ were the thermodynamic temperature of ordinary
degrees of freedom, a bath at the bound would carry an energy density of order
$a_{\rm rad}T^4\sim10^{51}$~J\,m$^{-3}$, with $a_{\rm rad}$ the radiation constant; the
survivor is therefore a non-thermodynamic
noise field. Its non-reciprocal noise heats each pulsar's centre-of-mass motion at
$3\gamma\kB\Teff=2\pi C\hbar G\rho_{\kstar}=8\times10^{-27}$~W at $C=1$, independent of
$\Teff$, so the double pulsar does not constrain it. Noise with and without
back-action are thus not two kinds of model but the two ends of one family,
parametrized by $\Teff$, and the pulsars allow only $\Teff/C>3.3\times10^{16}$~K. This
end of the family, with every bath above that temperature, is escape (E1).

It is not the only escape. A bath at ordinary temperature can still hide where its
kilometre-scale behaviour differs from its laboratory-scale behaviour:
\begin{enumerate}
\item[(E2)] \emph{an infrared cut:} the kernel departs from $1/k^2$ below some
$k_{\rm IR}\gg1/\RNS$. The coherent drag then comes only from the star's density
structure above $k_{\rm IR}$. For a sharp-edged uniform sphere that fraction is
$0.955/(k_{\rm IR}\RNS)$, $6.8\times10^{-7}$ at $k_{\rm IR}=100$~m$^{-1}$; a smooth
envelope lowers it further, and we have not modelled the crust. The granular part
does not rescue the bound: at the X-ray floor $R_0=4.5$~\AA$\,C^{1/3}$ of
Section~\ref{sec:survivor} the matter's structure factor at $k\sim1/R_0$ is of order
$10^{-6}$, so it gives only $\Teff\gtrsim10^{-7}\,C^{-1/3}$~K, and only if the bath is
white up to $c_1/R_0\sim10^{17}$~s$^{-1}$. An infrared cut leaves no useful bound;
\item[(E3)] \emph{a slow bath:} a correlation time longer than
$\RNS/(10v_{\max})=1.4$~ms at kilometre wavelengths violates (W) and suppresses the
drag, while the bath can still be white at laboratory $k$;
\item[(E4)] \emph{a scale-dependent temperature:} $\Teff(k)$ finite at laboratory $k$
but above $3.3\times10^{16}\,C$~K at $k\lesssim10/\RNS$;
\item[(E5)] \emph{active modes:} a non-KMS state with $\omega\chi''<0$ at $k>\kstar$
violates (P) and can cancel the drag from $k<\kstar$.
\end{enumerate}
A bath that co-moves with each body (non-linear entrainment, violating (L) and (S)
locally) also escapes, at the price of having no rest frame. These escapes are a
class, not a corner: any bath whose correlation length or temperature differs between
$1~\mu$m and $1$~km passes.

\section{The survivor: Di\'{o}si's model, and the region the data allow}
\label{sec:survivor}

The limit $\Teff=\infty$ needs a precise statement before it can be compared with
data: which density the noise couples to, and how the density is smeared.

\begin{definition}[Surviving rate clause]
\label{def:survivor}
The full mass density of matter, nuclei and electrons, taken as the
number-conserving (non-relativistic) density $\hat O=\sum_a m_a\psi_a^\dagger\psi_a$, so
that $\hat O\,\Omega=0$ on the vacuum, and convolved with a normalized Gaussian
$\propto e^{-r^2/2R_0^2}$, sees classical, symmetric, white potential noise with the
correlation~\eqref{eq:dp-noise} and does not act back on it ($\Teff=\infty$). The
master equation is Di\'{o}si's with coefficient $C$, and
$\Gamma=C\EG/\hbar$ with $\EG$ evaluated on the smeared density.
\end{definition}

\noindent Here $\psi_a$ is the field operator of the particle species $a$, of mass
$m_a$. This is Di\'{o}si's original model with a Gaussian
cutoff~\cite{Diosi1987,Diosi1989}, not a new model; the number-conserving density is the
one it uses, and it leaves the vacuum unheated in every noise realization. Densities with
pair terms are excluded: white noise coupled to them excites the vacuum without bound.
What the preceding sections add is the bound on the model's dissipative relatives.
There is no friction and no
detailed-balance factor, so every bound on Di\'{o}si--Penrose noise applies directly.
Minimal-noise results for non-quantized Newtonian gravity bound from the other side
what such a channel must add~\cite{CarneyTaylor2023,Fabiano2026}. Two parameters
remain, $C$ and $R_0$. No argument here fixes $C$; taking it of order one is a
naturalness assumption, not an outcome.

\paragraph{Why a density smearing.}
The smearing must give the momentum diffusion a finite $k^2$ moment. Smearing the full
density by $e^{-k^2R_0^2/2}$ per factor gives the kernel $(4\pi/k^2)\,e^{-k^2R_0^2}$
and, for any constituent of mass $m$, nucleus or electron,
\begin{equation}
  \frac{d\langle p^2\rangle}{dt}=4\pi C\hbar G\,m^2\!\int\!\frac{d^3k}{(2\pi)^3}\,e^{-k^2R_0^2}
  =\frac{C\hbar G\,m^2}{2\sqrt\pi\,R_0^3},\qquad
  \frac{P}{M}=\frac{1}{2m^2}\frac{d\langle p^2\rangle}{dt}=\frac{CG\hbar}{4\sqrt\pi\,R_0^3},
  \label{eq:heating}
\end{equation}
a heating rate per unit mass independent of $m$. A cutoff of the kernel instead,
$(1-e^{-r/R_0})/r$ with Fourier transform $4\pi/[k^2(1+k^2R_0^2)]$, falls only as
$k^{-4}$; for constituents of size $r_N$ its $k^2$ moment is $2R_0/r_N$ times the
Gaussian one and diverges for point electrons. The same divergence appears if only
nuclei are smeared. We therefore smear the full mass density with a Gaussian, the form
used in the published bounds.

\paragraph{Converting the bounds.}
To leading order, spontaneous radiation and heating are both proportional to
$C/R_0^3$. A lower bound
$R_{\rm pub}$ published at normalization $C_{\rm pub}$ becomes
\begin{equation}
  R_0>R_{\rm pub}\,(C/C_{\rm pub})^{1/3}.
  \label{eq:convert}
\end{equation}
Table~\ref{tab:bounds} lists the bounds at $C=1$; Appendix~\ref{app:norm} derives each
$C_{\rm pub}$ from the cited paper's own formula. As an independent check,
Eq.~\eqref{eq:heating} reproduces the heating figures of
Ref.~\cite{VinanteUlbricht2021}, and the XENONnT statement that it improves on
MAJORANA by a factor of five~\cite{XENONnT2026} holds only for the corrected MAJORANA
value~\cite{Arnquist2023Erratum} read at $C=8\pi$, where the ratio is $5.2$.
The LISA Pathfinder row is the analysis of Ref.~\cite{Dai2024}, $285.5$~fm;
the earlier analysis of the 2016 data gave $40.1$~fm~\cite{Helou2017}.

\begin{table}[tb]
\centering
\small
\caption{Published lower bounds on $R_0$ ($95\%$ C.L.\ for MAJORANA and XENONnT, $0.95$
Bayesian probability for Gran Sasso; the heating, force-noise and neutron-star rows are the authors' stated
bounds, without a confidence level), converted to $C=1$ by Eq.~\eqref{eq:convert}.
The Gran Sasso, MAJORANA and XENONnT searches look for spontaneous X- and $\gamma$-ray
emission from germanium or xenon; the others bound heating or force noise.}
\label{tab:bounds}
\begin{tabular}{@{}lccc@{}}
\toprule
Search & published $R_0$ (m) & $C_{\rm pub}$ & $R_0$ at $C=1$ (m) \\
\midrule
XENONnT, 1--140 keV, 95\%~\cite{XENONnT2026} & $4.5\times10^{-10}$ & $1$ & $4.5\times10^{-10}$ \\
MAJORANA, 19--100 keV, 95\%~\cite{Arnquist2022,Arnquist2023Erratum} & $2.54\times10^{-10}$ & $8\pi$ & $8.7\times10^{-11}$ \\
Gran Sasso, 1--3.8 MeV, $P=0.95$~\cite{Donadi2021} & $0.54\times10^{-10}$ & $8\pi$ & $1.8\times10^{-11}$ \\
Cryostat heat leak, 10 pW/kg~\cite{VinanteUlbricht2021} & $4.6\times10^{-12}$ & $1$ & $4.6\times10^{-12}$ \\
Neptune internal heat, 20 pW/kg~\cite{VinanteUlbricht2021} & $3.7\times10^{-12}$ & $1$ & $3.7\times10^{-12}$ \\
LISA Pathfinder force noise~\cite{Dai2024} & $2.9\times10^{-13}$ & $1$ & $2.9\times10^{-13}$ \\
Neutron-star heating~\cite{TilloyStace2019} & $\gtrsim10^{-13}$ & $1/2$ & $\gtrsim1.3\times10^{-13}$ \\
\bottomrule
\end{tabular}
\end{table}

Because every
bound scales in the same way with $C$, one search sets the floor on $R_0$ at every
$C$, and because more smearing means less noise, no null result sets a ceiling:

\begin{proposition}[Allowed region]
\label{prop:region}
The surviving rate clause is consistent with the data of Table~\ref{tab:bounds} if
and only if
\begin{equation}
  R_0>4.5\times10^{-10}~\mathrm{m}\;C^{1/3},
  \label{eq:region}
\end{equation}
set by XENONnT at every $C$ at which Eq.~\eqref{eq:convert} holds. No published noise observable bounds $R_0$ from above.
\end{proposition}

\begin{proof}
At leading order all bounds scale as Eq.~\eqref{eq:convert}, so their order does not depend on $C$,
and XENONnT is the largest at $C=1$, by a factor $5.2$ in $R_0$ over MAJORANA. For the
upper side: the kernel $e^{-k^2R_0^2}/k^2$ is pointwise non-increasing in $R_0$, so
every positive functional of the noise, $\EG$, heating, force noise and emission, is
non-increasing in $R_0$. A null result for such an observable bounds $R_0$ only from
below.
\end{proof}

\noindent The data therefore constrain only the combination $C/R_0^3$, and only from
one side. At the edge of the region the heating is
$P/M=G\hbar/[4\sqrt\pi\,(4.5~\text{\AA})^3]=1.1\times10^{-17}$~W\,kg$^{-1}$, independent
of $C$ and six orders below the cryostat floor. The leading power law $R_0^{-3}$ is
used down to atomic scales; XENONnT itself rescales a fixed spectral shape by
$R_0^{-3}$ from its best fit at $9.1$~\AA, and a change in the atomic emission rate
moves Eq.~\eqref{eq:region} by the cube root of that change. For $C\ll1$, where
Eq.~\eqref{eq:region} falls below atomic size, the conversion is not validated. In
particular, Penrose's own suggestion of a nuclear-size smearing,
$R_0\approx10^{-15}$~m, is excluded at leading order unless $C<1.1\times10^{-17}$.
Two candidate upper
bounds do not apply. Inverse-square-law tests constrain a smearing of the Newtonian
\emph{force}; here the mean field is that of general relativity and only the noise
is smeared. A requirement that the noise also make macroscopic bodies classical
within a fixed time~\cite{Figurato2024} would cap $R_0$; the survivor is a
decoherence clause, not a solution of the measurement problem, and we do not impose
it. Figure~\ref{fig:region} shows the region.

\begin{figure}[tb]
\centering
\includegraphics{fig-region.pdf}
\caption{The $(C,R_0)$ plane of the surviving rate clause. Each sloping line is a
published lower bound on $R_0$ converted with the leading-order
rule~\eqref{eq:convert}: radiation searches (solid), heating (dashed) and force
noise (dotted). XENONnT (thick) binds at every $C$ shown, and the grey region is
excluded. Nothing bounds $R_0$ from above. The vertical dashed line marks Di\'{o}si's
normalization $C=1$. Below the horizontal dotted line, $R_0<a/10$ for a sphere of
radius $a=150$~nm, the rate of Section~\ref{sec:prediction} depends on $R_0$ by at
most $4\%$ for $d\geq2a$ and $17\%$ at any $d$.}
\label{fig:region}
\end{figure}

\section{The prediction: a visibility measurement gives \texorpdfstring{$C$}{C}}
\label{sec:prediction}

To leading order every non-interferometric bound of Table~\ref{tab:bounds} measures
$C/R_0^3$ and cannot separate $C$ from the free $R_0$. An interferometer can, because
$\EG$ is dominated by wavelengths of the size of the body, which a smearing
$R_0\ll a$ does not affect. The proposition makes this quantitative for a sphere.

\begin{proposition}[Rate at all separations]
\label{prop:saturated}
For a uniform sphere of mass $M$, radius $a$ and density $\rho$, with
interatomic spacing $\lesssim R_0\ll a$, in a superposition with separation $d$,
\begin{equation}
  \Gamma=\frac{C}{\hbar}\,\frac{GM^2}{a}\,f\!\Bigl(\frac da\Bigr)\bigl[1+\varepsilon\bigr],
  \label{eq:saturated}
\end{equation}
with $f$ of Eq.~\eqref{eq:EG-sphere} and $|\varepsilon|\leq(3/\sqrt\pi)R_0/a$ at every
$d$. To leading order, $\varepsilon=-\frac94\frac{R_0^2}{a^2}\frac{s(1-s^2/12)}{f(s)}$
for $R_0\ll d<2a$ (hence $-\frac92R_0^2/(ad)$ for $R_0\ll d\ll a$),
$\varepsilon\to-(3/\sqrt\pi)R_0/a$ for $d\ll R_0$, and $\varepsilon=-3R_0^2/(a^2f)$ for
$d\geq2a$. For $d\geq2a$ the rate saturates,
\begin{equation}
  \Gamma_{\rm sat}\equiv\lim_{d\to\infty}\Gamma
  =\frac{6C}{5\hbar}\,G\Bigl(\frac{4\pi\rho}{3}\Bigr)^{1/3}M^{5/3}.
  \label{eq:gamma-sat}
\end{equation}
To this accuracy the rate does not depend on $R_0$.
\end{proposition}

\begin{proof}
Equation~\eqref{eq:EG-sphere} and Appendix~\ref{app:energy} give $f$. Smearing
multiplies the kernel by $e^{-k^2R_0^2}=1-k^2R_0^2+\dots$. The $k^2R_0^2$ term is the
contact term $-4\pi R_0^2\,\delta^3(\mathbf{x}-\mathbf{y})$, so
$\delta\EG=-2\pi GR_0^2\int(\Delta\rho)^2d^3x=-2\pi GR_0^2\rho^2V_\triangle(d)$, with
$V_\triangle$ the volume of the symmetric difference of the two balls,
$2\pi a^2d(1-d^2/12a^2)$ for $d<2a$ and $8\pi a^3/3$ beyond. Dividing by
$\EG=GM^2f/a$ gives the three leading forms. When $d\lesssim R_0$ the density
difference is a dipole layer thinner than $R_0$, the expansion in $R_0^2$ fails, and
the exact correction saturates at $-(3/\sqrt\pi)R_0/a$; $|\varepsilon|$ grows
monotonically as $d$ decreases, which gives the bound at every $d$. The expansion is
not analytic in $R_0$: the step edges of the balls add terms of order $(R_0/a)^3$,
$+(6/\sqrt\pi)(R_0/a)^3\,GM^2/a$ for disjoint balls. Between disjoint balls the cross
term changes only by terms exponentially small in $(d-2a)/R_0$; at contact, $d=2a$,
the smeared tails overlap only within a region of volume of order $aR_0^2$ around the
contact point, so the change is of higher order in $R_0/a$ than the self-term
correction. With $a=(3M/4\pi\rho)^{1/3}$ the limit $d\to\infty$ gives
$\Gamma_{\rm sat}$.
\end{proof}

\noindent The proposition means that an interferometer does not see $R_0$ as long as
$R_0\ll a$: it measures $C$. Once the spheres no longer overlap the rate is set by
the self-energy $\frac65GM^2/a$ minus the cross term $GM^2/d$:
$\EG(d)/\EG(\infty)=1-5a/6d$ is $0.583$ at $d=2a$ and within $10\%$ of saturation for
$d\geq8.33\,a$. The degeneracy between $C$ and $R_0$ reopens only for $R_0\sim a$. In
the allowed
region~\eqref{eq:region} $R_0$ exceeds the interatomic spacing of about $2.5$~\AA{} for
$C>0.17$, so the continuum density applies. Uncorrelated point nuclei would add at most
$G\sum_im_i^2[1/(\sqrt\pi R_0)-\operatorname{erf}(d/2R_0)/d]$ to $\EG$; for silica
($\sum m_i^2/\sum m_i=21.6$~u) this is at most $4\times10^{-3}$ of $\EG$ at
$R_0=4.5$~\AA{} and below $10^{-4}$ for $d\geq10$~nm.

\begin{figure}[tb]
\centering
\includegraphics{fig-rate.pdf}
\caption{Decoherence time $\tau=\hbar/(C\EG)$ at $C=1$ against sphere radius, for
silica and for $\rho=5000$~kg\,m$^{-3}$, at $d\gg a$ (solid), $d=2a$ (dashed) and
$d=0.01\,a$ (dotted), for $R_0\ll a$, where it depends on $R_0$ by at most
$1.7\,R_0/a$. The squares mark $1~\mu$g of silica at $d=1$~mm and at $d=1~\mu$m, the
circle the MAQRO-class sphere at $d\gg a$. The horizontal line is a free-evolution
time of $100$~s. The time scales as $1/C$.}
\label{fig:rate}
\end{figure}

\paragraph{Benchmarks.}
For $1~\mu$g of silica ($\rho=2200$~kg\,m$^{-3}$, $a=47.7~\mu$m) at $d=1$~mm,
$\EG=24.2\,GM^2/d$ and
the decoherence time is
\begin{equation}
  \tau=\frac{\hbar}{C\EG}=\frac{65.4~\mathrm{ps}}{C}.
  \label{eq:tau-silica}
\end{equation}
In the overlapping regime the time grows as $1/d^2$,
$C\tau=2a^3\hbar/(GM^2d^2)$ for $d\ll a$, which gives $\tau=0.343~\mu\mathrm{s}/C$ at
$d=1~\mu$m ($0.346~\mu\mathrm{s}/C$ with the full $f$). Appendix~\ref{app:energy} lists the values at other separations and the
size of the smearing corrections. Proposed nanosphere
superpositions have $d\lesssim a$~\cite{RomeroIsart2011},
so the overlapping branch of $f$ is the one they test. A space platform of the MAQRO
class~\cite{Kaltenbaek2016,Kaltenbaek2022}, with free evolution of order $100$~s,
reaches $d\sim a$: a sphere of $a=150$~nm and $\rho=5000$~kg\,m$^{-3}$ has
$\tau=39.5~\mathrm{s}/C$ for $d\gg a$. A silica sphere needs
$a\geq173~\mathrm{nm}\;C^{-1/5}$ for $\Gamma\times100~\mathrm{s}\geq1$ at $d\gg a$.
Figure~\ref{fig:rate} shows the decoherence time against radius.

\paragraph{What a measurement determines.}
At any separation $C=\hbar\Gamma_{\rm grav}/\EG$, with $\EG$ known from $M$, $a$ and
$d$, where $\Gamma_{\rm grav}$ is the measured visibility decay rate after the known
decoherence channels (residual-gas collisions, black-body emission, scattering and
absorption~\cite{RomeroIsart2011,GallisFleming1990}, trap and recoil noise) have been
subtracted. If the residual is the survivor's and $R_0\ll a$, one measurement
determines $C$. The saturated
regime $d\geq2a$ needs no knowledge of $d$; the overlapping regime needs $d$
calibrated, since $\tau\propto d^{-2}$, and in exchange gives the steepest signal.
Scanning $d$ across $d\sim a$ over-determines $C$, since $f$ has no free parameter.
A rate below the prediction means either a smaller $C$ or $R_0\gtrsim a$; the two are
separated by the radius dependence, $\Gamma\propto a^5\rho^2$ at fixed $C$ in the
saturated regime against a suppression once $R_0$ approaches $a$. A null residual
excludes the survivor at the tested $(C,R_0)$.

\section{Discussion: what an observed rate would mean}
\label{sec:discussion}

A rate of Di\'{o}si--Penrose form observed for an isolated, inertial, equal-mass
spatial superposition would not confirm a derivation from quantized linearized
gravity or from a thermal medium whose noise extends to kilometre scales. By
Proposition~\ref{prop:ground} and Corollary~\ref{cor:pulsar} it would signal one of
the following: noise without back-action, or a bath at $\Teff/C>3.3\times10^{16}$~K
(E1); a bath that differs at kilometre scales (E2--E5) or co-moves with each body; a
horizon; physics outside the hypotheses of Section~\ref{sec:known}; or non-unitary
reduction. If it is the survivor's, its size gives $C$
(Section~\ref{sec:prediction}). The survivor itself is not derived here from
anything. Closing the escapes E2--E5 needs the high-$k$ structure of neutron stars,
which we have not modelled, or bodies resolved at scales between the laboratory and
the star.

\paragraph{Emergent-gravity programmes.}
In programmes where the Einstein equation is an equilibrium condition of diamond
entanglement~\cite{Jacobson1995,Jacobson2015}, the vacuum gives no Gaussian white floor
(Proposition~\ref{prop:ground}), and a medium at finite temperature that meets the
hypotheses of Theorem~\ref{thm:drag} drags (Corollary~\ref{cor:pulsar}). A rate linear
in $G$ in such a programme is therefore an additional postulate of the Di\'{o}si type,
with $C$ not fixed, unless the medium uses one of the escapes E2--E5.

\appendix
\section{The energy \texorpdfstring{$\EG$}{E\_G} of two uniform spheres}
\label{app:energy}

With $\int d^3k\,(2\pi)^{-3}\,4\pi k^{-2}f(\mathbf{k})=(2/\pi)\int_0^\infty dk\,\langle f\rangle$
for any angle average $\langle f\rangle$, Eq.~\eqref{eq:dp-rate} reads
\begin{equation}
  \EG=\frac{G}{\pi}\int_0^\infty dk\,\bigl\langle|\Delta\tilde\rho_{\mathbf{k}}|^2\bigr\rangle ,
  \label{eq:EG-fourier}
\end{equation}
with the angle average~\eqref{eq:drho} and the form factor of a uniform sphere,
$\tilde\rho(k)=3M(\sin ka-ka\cos ka)/(ka)^3$. The proxy response~\eqref{eq:J} has
reorganization energy $\pi^{-1}\int_0^\infty\chi''_B\,\omega^{-1}d\omega$ equal
to~\eqref{eq:EG-fourier}, which fixes its normalization; its small-$\omega$ expansion
gives the $\omega^3$ law, and $\Lambda_2/\hbar=(G/\pi\hbar c)\int_0^\infty
\langle|\Delta\tilde\rho_{\mathbf{k}}|^2\rangle\,k^{-1}dk$ gives the values quoted in
Section~\ref{sec:known}. In position space, with $\iint\rho\rho\,|\mathbf{x}-\mathbf{y}|^{-1}
=(6/5)M^2/a$ for each ball (twice the self-energy $\frac35GM^2/a$ divided by $G$) and
$\iint\rho_L\rho_R\,|\mathbf{x}-\mathbf{y}|^{-1}=M^2/d$ for disjoint balls (Newton's
shell theorem),
\begin{equation}
  \EG=\frac G2\Bigl[2\cdot\frac{6M^2}{5a}-\frac{2M^2}{d}\Bigr]
  =GM^2\Bigl(\frac{6}{5a}-\frac1d\Bigr)\qquad(d\geq2a).
\end{equation}
For overlapping balls, $s=d/a<2$, the cross term is the Newtonian potential, at
distance $d$, of the autocorrelation of one ball, $\rho^2\pi(4a+r)(2a-r)^2/12$ for
$r<2a$, which has total mass $M^2$; the shell theorem then gives
\begin{equation}
  \EG=\frac{GM^2}{a}\Bigl(\frac{s^2}{2}-\frac{3s^3}{16}+\frac{s^5}{160}\Bigr)
  \;\xrightarrow{\;s\to0\;}\;\frac{GM^2d^2}{2a^3}.
  \label{eq:EG-overlap}
\end{equation}
Both branches agree at $s=2$, where $\EG=0.7\,GM^2/a$, with first derivative $1/4$,
second $-1/4$ and third $3/8$; the fourth jumps by $9/4$.

\paragraph{Numerical values.}
For the benchmark of Section~\ref{sec:prediction}, $1~\mu$g of silica with
$a=47.7~\mu$m and $R_0\ll a$, Eq.~\eqref{eq:saturated} gives the decoherence time
$\tau=\hbar/(C\EG)$ at separation $d$ as
\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
$d$ & $10$~nm & $100$~nm & $1~\mu$m & $10~\mu$m & $2a$ & $1$~mm\\
\midrule
$C\tau$ & $3.43$~ms & $34.3~\mu$s & $0.346~\mu$s & $3.72$~ns & $108$~ps & $65.4$~ps\\
\bottomrule
\end{tabular}
\end{center}
and $62.8~\mathrm{ps}/C$ as $d\to\infty$. The smearing correction at $R_0=4.5$~\AA{}
is $(5/2)(R_0/a)^2=2\times10^{-10}$ for $d\to\infty$ and $2\times10^{-8}$ at
$d=1~\mu$m. The sphere of $a=150$~nm and $\rho=5000$~kg\,m$^{-3}$ has
$\tau=283~\mathrm{s}/C$ at $d=100$~nm, $67.8~\mathrm{s}/C$ at $d=2a$ and
$39.5~\mathrm{s}/C$ for $d\gg a$.

\section{Normalization of the published bounds}
\label{app:norm}

The conversion~\eqref{eq:convert} needs the normalization $C_{\rm pub}$ of each bound
in Table~\ref{tab:bounds}, measured against Di\'{o}si's master equation,
\begin{equation}
  \dot{\hat\rho}=-\frac{C\,G}{2\hbar}\iint d^3x\,d^3y\,
  \frac{[\hat M(\mathbf{x}),[\hat M(\mathbf{y}),\hat\rho]]}{|\mathbf{x}-\mathbf{y}|},
  \qquad C=1~\text{(Di\'{o}si)} ,
  \label{eq:diosi-me}
\end{equation}
with $\hat M$ the Gaussian-smeared mass density. Equivalently, the noise is that of
Eq.~\eqref{eq:dp-noise} and the energy functional of Eq.~\eqref{eq:dp-rate} carries
the prefactor $G/2$.

\paragraph{Penrose normalization, $C_{\rm pub}=8\pi$.}
Donadi \emph{et al.}~\cite{Donadi2021} write the master equation with prefactor
$4\pi G/\hbar$ in place of $G/(2\hbar)$, a ratio $8\pi$, and their Supplementary
Information states that their rates agree with Di\'{o}si's apart from that factor.
The MAJORANA analysis~\cite{Arnquist2022,Arnquist2023Erratum} uses the same
convention, which we check from its own emission formula. At $C=1$ the
acceleration $\mathbf{a}=-\nabla\Phi$ of a point charge in the smeared noise is white,
with $\langle a_ia_j\rangle=D\,\delta_{ij}\delta(t-s)/3$ and
\begin{equation}
  D=\int\!\frac{d^3k}{(2\pi)^3}\,k^2\,\frac{4\pi\hbar G}{k^2}\,e^{-k^2R_0^2}
  =\frac{\hbar G}{2\sqrt\pi\,R_0^3}.
  \label{eq:accel-noise}
\end{equation}
Larmor emission from this acceleration gives, per charge $e$,
\begin{equation}
  \frac{d\Gamma}{dE}=\frac{e^2D}{6\pi^2\varepsilon_0c^3\hbar E}
  =\frac{1}{12\pi^{5/2}}\,\frac{e^2G}{\varepsilon_0c^3R_0^3E}.
  \label{eq:larmor}
\end{equation}
The corresponding coefficient in MAJORANA's rate formula, per $Z^2$, is
$2/(3\pi^{3/2})$, which is $8\pi$ times $1/(12\pi^{5/2})$; the factor-of-five
statement checked in Section~\ref{sec:survivor} confirms the reading.

\paragraph{Di\'{o}si normalization, $C_{\rm pub}=1$.}
XENONnT~\cite{XENONnT2026} states that it follows the Di\'{o}si as opposed to the
Penrose convention, which differ by $8\pi$. Vinante and
Ulbricht~\cite{VinanteUlbricht2021} give the heating per particle as
$G\hbar m/(4\sqrt\pi R_0^3)$, which is Eq.~\eqref{eq:heating} at $C=1$. For a uniform
sphere at large separation, Howl, Penrose and Fuentes write the Penrose time as
$5\hbar R/(6GM^2)$~\cite{HowlPenroseFuentes2019}, which is $\hbar/\EG$ with
Eq.~\eqref{eq:gamma-sat} at $C=1$. For the LISA Pathfinder row we take $C_{\rm pub}=1$;
recomputing the bound of Ref.~\cite{Helou2017} from its force-noise formula and data
with that reading reproduces its $40.1$~fm. The force-noise rows sit three orders of
magnitude below XENONnT, so a factor $8\pi$ would not change the binding bound.

\paragraph{Tilloy and Stace, $C_{\rm pub}=1/2$.}
Ref.~\cite{TilloyStace2019} uses the heating coefficient $G\hbar m/(8\sqrt\pi r_c^3)$,
half of Eq.~\eqref{eq:heating}. Its bound is an estimate for the conservative surface
temperature of PSR J1840$-$1419 with unit emissivity, not a confidence limit.


\end{document}